\documentclass[11pt]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,array,booktabs}
\usepackage[hyphens]{xurl}
\usepackage[hidelinks]{hyperref}
\newcommand{\dens}{\underline d}
\newcommand{\upper}{\overline d}
\newcommand{\doi}[1]{\href{https://doi.org/10.5281/zenodo.#1}{10.5281/zenodo.#1}}
\newcommand{\companiontag}{45a-romanoff-survey-v1}
\newcommand{\companion}{\href{https://github.com/fortunto2/discovery-lab-results/tree/\companiontag/results/45a-romanoff-survey}{\footnotesize\texttt{github.com/fortunto2/discovery-lab-results/\allowbreak tree/\companiontag{}/\allowbreak results/45a-romanoff-survey}}}
\title{Densities of primes plus sparse sequences\\[3pt]\large A survey of bounds and their computational evidence}
\author{Rustam Salavatov}
\date{15 December 2026}
\DeclareMathSizes{10}{10}{7}{7}
\DeclareMathSizes{9}{9}{7}{7}
\begin{document}
\maketitle
\begin{abstract}
The sums of a prime and a positive power of two have about $1/\log 2$
representations per integer on average, yet fewer than half the integers
occur. We compare the estimates for the size of the image, the
multiplicity of its elements and the size of its complement. We trace
which numerical lower bounds depend on an erroneous series estimate,
recompute a period-24 lower bound from published singular sums, and
check selected finite calculations for powers and recurrences.
The catalogue distinguishes statements of theorems, conditional
computations, finite searches and extrapolations.
\end{abstract}

\section{What is counted?}
Write $A_b=\{p+b^k:p\text{ prime},\ k\ge1\}$ and let $r_b(n)$ count
the pairs giving $n$. Throughout, $\dens A$ and $\upper A$ are the liminf
and limsup of $|A\cap[1,x]|/x$. The binary problem is often called
$C_{45}$~\cite{U01}. Restricting its image to odd integers loses at most
$O(\log x)$ values from $p=2$. Counting relative to the odds instead
doubles the density. Thus the Habsieger--Roblot upper bound
$0.9818818607968211912960156368$ becomes
$0.4909409303984105956480078184$ (U05)~\cite{L03}.
Adding exponent zero changes a single-shift count by at most $\pi(x)$.

For fixed integer $b\ge2$, the prime number theorem gives
\[
 \sum_{n\le x}r_b(n)=\sum_{b^k\le x}\pi(x-b^k)\sim x/\log b.
\]
Indeed the $O_b(\log\log x)$ powers above $x/\log x$ cost
$O_b(x\log\log x/\log x)$ and the other terms are uniformly
asymptotic to $x/\log x$. A bound on the mean alone permits all the
representations to concentrate on a small set.

\section{Current best bounds by problem}
These are the strongest unconditional comparisons in the catalogue
for densities among all integers. The last row counts odd exceptions
up to $x$. For $b=4,8,9$ we give only general and elementary bounds.
CRT excludes $0$ modulo primes dividing $b$ and $1$ modulo primes
dividing $b-1$, up to density-zero exceptions.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Problem & Lower, best proved (source) & Upper, best proved (source)\\\midrule
\multicolumn{3}{@{}l}{Prime plus $b^k$, by base $b$}\\
\csname @@input\endcsname bases.tex
\midrule
$p+F_k$ & $\ge 0.143$ (F04) & $<1$ (F08)\\
$p+L_k$ & $>0$ (F02) & $<1$ (F07--08)\\
Two powers, $N(x)$ & $\gg_\eta x^{1-(4+\eta)\log_3 x/\log_2 x}$ (A11) & $\le(0.38859115+o(1))x$ (this survey, from L21)\\
\bottomrule
\end{tabular}
\end{center}
Here $\log_j$ denotes the $j$-fold iterated logarithm and $\eta>0$.
F04 counts one through 37 representations, a subset of the support. For two positive exponents, translating the
odd binary support by $2$ gives represented odds of lower density
at least $0.11140885$. Subtract this from $1/2$ to bound $N(x)/x$.
\paragraph{Conditional.} L20 gives $0.119630$ for the binary problem
with uniform sieve multiplier $6.7814$ and local multiplier $8$.
\paragraph{Refuted.} R01 concerns a series input and A05 a printed
progression. Neither supplies an endpoint. The disputed figures in
Planitzer's Table~5.1~\cite{Pla15} appear separately below.

Our binary paper (\doi{25206004}), five-base paper v2
(\doi{25206022}) and certificate archive RC (\href{https://github.com/fortunto2/romanoff-c45/tree/v1.5.0}{v1.5.0},
all versions
\doi{24796676}) supply L21, U23 and the five numerical base pairs~\cite{L21,B3e,B3b,U11}.
The full table in Appendix~\ref{catalogue} keeps intermediate versions.
Several rows can come from one calculation. We make no claim of
exhaustive coverage or of existence of a limiting density.
We focus on sparse additive shifts and their exceptions.
Ding and Verwee~\cite{DV26} and the preprint on Erd\H{o}s
\#9~\cite{Short9} study distribution in short intervals.
We compare global densities here. General
Goldbach estimates, unrestricted additive bases, squarefree summands
and analogues outside the integers enter only as comparisons.
\section{From moments to lower bounds}
If $S_i=\sum_{n\le x}r(n)^i$, Cauchy--Schwarz gives at least
$S_1^2/S_2$ represented integers. Romanoff's bound $S_2\ll_b x$
therefore gives positive lower density~\cite{Rom34,L01,M02}. In the expansion
of $S_2$ a collision counts primes at distance $b^j-b^k$. For $q\nmid b$
the condition $q\mid b^j-b^k$ reduces to
$\operatorname{ord}_q(b)\mid j-k$. This is the source of the order
weights in the sieve. Erd\H{o}s's higher moment estimates for the
binary sequence (M03) allow large values on a small set~\cite{M03}.
Indeed, for $\ell=2^m-1$ every power survives in class zero, giving
mean $\ell/(\varphi(\ell)\log 2)$ there. Taking $m$ factorial makes
this mean arbitrarily large. A second moment in a fixed such class
then gives positive lower density above any fixed multiplicity
threshold (M11, M17)~\cite{L05}.

\subsection{Integral multiplicity}
Let $S_2\le D S_1$. For integers $r\ge1$ and $j\ge1$,
$(r-j)(r-j-1)\ge0$. At $r=0$ the numerator below vanishes, hence
\[
 {\bf1}_{r>0}\ge\frac{(2j+1)r-r^2}{j(j+1)},\qquad
 \#\{r>0\}\ge S_1\max_{j\ge1}\frac{2j+1-D}{j(j+1)} .
\]
This form of Pintz's inequality also works at integral $D$
\cite{L05,L14}. A different polynomial, $2r-r^2\le{\bf1}_{r=1}$,
gives $(2-D)S_1$ for uniqueness. It is useful when $D<2$.
Bounds on the frequency of $1\le r\le16$ or $1\le r\le15$
(M05--06) alone cannot give that conclusion. For M05--07 we
interpret the reports on Chen--Sun and Pintz~\cite{CS04,L04,L05}
as counting represented integers. The literal upper limit on the
number of representations in the ESP introduction permits zero.

For odd $\ell$, write $P=\operatorname{ord}_\ell(2)$ and
$E_a=\{i\bmod P:(a-2^i,\ell)=1\}$. With $s_a=|E_a|$, the class
first moment is
\[
 S_{1,a}=\frac{s_a x}{P\varphi(\ell)\log 2}+o(x).
\]
A prime dividing $\ell$ contributes only $O_\ell(\log x)$ pairs.
Classwise estimation permits a separate $j$ for each class. A bound
for the sum of all pair counts can restrict their allocation further.
A smaller constant valid for the sum alone cannot simply replace
the local constant in every class.

\subsection{Conditional comparisons}
The columns below are sieve multipliers in the pair-count convention
of the cited calculations. A dash means that no separate constraint
is used. All density values in this panel use all positive integers.
Rows marked R01 also have a failed tail input. The source's
hypothetical assumption does not remove that dependency
\cite{L05,L11,L14,L18,T01,T03,T05,T07}.
\begin{center}\small
\begin{tabular}{@{}lll l@{}}
\toprule
Rows & Class & Total & Interpretation\\\midrule
L10 & 7.8209 & --- & Uniform extension assumed\\
L11 & --- & 6.7814 & Global calculation, R01\\
L12, L13 & 7.8209, 6.7814 & same respectively & Hypothetical throughout\\
L15, T02, T04, T06, T07 & 8 & 6.7814 & Additional constraint, R01\\
L18--20 & 8 & 7.8342, 7.8209, 6.7814 & Three uniform inputs\\
\midrule
\multicolumn{4}{l}{Tomar's floating evaluations on the initial modulus, R01}\\
T08--10 & 8 & 6.5, 6, 4 & 0.121009, 0.127623, 0.174945\\
T11 & 7.8209 & 6.7814 & 0.118891\\
T12 & 8 & 7.8209 & 0.110119\\
\bottomrule
\end{tabular}
\end{center}
M07 instead assumes Romani's density and a twin-prime multiplier
of one in the convention of the historical discussion~\cite{L05}.
The numerical LP comparisons T14--16 retain both constants in the
catalogue.

\section{Audit of R01 and its consequences}
\subsection{The order series}
With the $m=1$ term defined as one, put
\[
 R_0=\sum_{\substack{m\ {\rm odd}\\m\ {\rm squarefree}}}
 \frac{1}{\operatorname{ord}_m(2)}\prod_{q\mid m}\frac1{q-2},
\]
where products indexed by $q$ run over primes. For a computed partial
sum $B$, the permissible residual mass is at most $U-B$ only if
$U$ is a valid upper bound. Eriksson's enclosure R02 and our R03
give, on intersection~\cite{L17,L21},
\[
 1.936677367451<R_0<1.9367786262.
\]
Eriksson first refuted R01 by a lower sum exceeding
$1.936666046253$~\cite{L17}. R03 independently excludes $1.93656$.
Pintz's own abstract~\cite{L04} claims $0.09368$ in 2006.
Platt and Trudgian~\cite[p.~55]{R01} attribute the product bound
$C_0R_0<1.2784421041$ to Pintz's Lemma~$2''$ and deduce
$R_0<1.93656$ (their $C_2$). Their 2015 paper is the source for
this quotation. The earlier density claim belongs to Pintz.

L\"u reports a lower bound of $0.09322$ (L06~\cite{Lu07}).
We have not checked whether the proof uses R01. ESP~\cite{L05} report
$0.093626$ after changing the incomplete sieve input in L04.
That change leaves R01 in place. Habsieger and Sivak-Fischler
\cite{HSF10} improve the prime-pair sieve for small differences.
Their abstract does not say how they bound the order series.
We exclude L07 from the comparison because the sieve improvement
alone leaves R01 unresolved.

\paragraph{Sensitivity of L11.}
In Johnston and Trudgian~\cite[eq.~(17) and \S4.1]{L11}, set
$D=1+6.7814 C_0 R_0/\log 2$ with $C_0\simeq0.66016181584687$.
Both substitutions give $13<D<14$. The expression
$(27-D)/(182\log 2)$ falls from $0.1069525582$ at $1.93656$
to $0.1069413651$ at $1.9367786262$, a change of about
$0.00001119$ holding the sieve input fixed.

All three density columns below use the full integer population.
The last column gives the separately certified comparison L21.
It does not reuse the failed tail. The middle column repeats
arithmetic under the original assumptions~\cite{L14,L16,L21}.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Calculation & Reported & Replay with R01 & Separate bound with R03\\\midrule
Tomar L14 & 0.110825 & 0.1108257386731 & $\ge0.11140885$\\
Giraudin L16 & 0.11096505 & 0.1109650514647637 & $\ge0.11140885$\\
\bottomrule
\end{tabular}
\end{center}
Tomar's printed evaluation $0.1108257388$ exceeds the separate
evaluator's result by about $1.27\cdot10^{-10}$. Both exceed
the displayed headline under the same failed assumption.
Holding Giraudin's partial sums fixed and inserting the upper ends
of R02 and R03 gives approximately 0.1108391 and 0.1108642
respectively (T17). These sensitivity calculations explain why
the replacement requires care. A formal derivation of $H\Rightarrow C$
can remain correct when an analytic premise in $H$ is false.
A separate proof of $C$ does not establish $H$ either.

\subsection{A period-24 calculation independent of R01}
Elsholtz and Schlage-Puchta (ESP) use eight singular sums
$S(t)$ for $t\mid24$ in the accessible preprint~\cite{L05}.
To bound the tail of $S(t)$ they use the Chen--Sun estimate
$2.7961\log D/D$~\cite{CS04}, stated as Lemma~1 in ESP,
in place of Pintz's Lemma~$2''$.
For $\ell=2^{24}-1$, set $C_2=\prod_{q>2}(1-(q-1)^{-2})$ and
$C_3(M)=\prod_{q\mid M}(q-1)/(q-2)$. With $s_a>0$, the limiting
second-to-first moment cap used in our replay is
\[
 D_a=1+\frac{8 C_2 C_3(\ell)}{24 s_a\log 2}
 \sum_{i,j\in E_a} S(\gcd(i-j,24)).
\]
The diagonal residues $i=j$ include distinct exponents. Counting
the masks $E_a$ by the Chinese remainder theorem gives 16,401
patterns including the empty set. The 144 empty classes have zero
weight. With the upper entries of ESP Table 1 and directed integer
rounding, the sum of the class contributions rounded down is
$0.107888582032473464$. This replay of L08 and L09 does not use R01.
It is conditional on the upper sums in ESP's Table~1, which we have not checked. It
also explains why the warning about R01 in a later comparison does
not transfer to this preprint calculation~\cite{L17,L11}.

\subsection{Multiplicity in a thin class}
Let $H$ be $1253689547594657608\bmod M$, $M=2^{240}-1$.
The only surviving exponent is $1\bmod240$. The relative first
moment is $X=M/(240\varphi(M)\log 2)$
($0.018480720564067698\ldots$). It bounds the relative density
of represented integers from above (M09).\footnote{Theorem~2
prints $0.01848$. The first moment gives $X<0.018481$.
Rounding $X$ down cannot justify the shorter upper bound, and this
calculation does not disprove that bound for the actual density.}
With the second-moment factor $D=1+c$, the lower bounds for
exactly one and at least one representation are $(1-c)X$ and
$(1-c/2)X$, respectively. Theorem~2 of ESP~\cite{L05} gives
$0.01557$ and $0.01702$ using $c=0.15705$.\footnote{We checked
the preprint dated 3 September 2014, pp.~9--10. In the proof of
Theorem~2, $0.1429$ is consistent with $C_1C_2C_3(M)/(240\log 2)$ rounded up with
$C_1=7.8209$ (Wu's constant, Remark~1). With $C_1=8+\varepsilon$
as in that remark, ESP's unchecked upper sum $1.0991$ gives
$c\approx0.1606$ as $\varepsilon\to0^+$, hence bounds of
$0.01551$ and $0.01699$. The set of uniquely represented integers
still has positive lower density.
No bound on Romanoff's constant depends on these digits.}
The printed product itself gives $1+0.1429(1.0991)=1.15706139$,
above the quoted $1.15705$ (the unrounded coefficient gives
$1.157006$, consistent with $1.15705$ at $C_1=7.8209$). The comments on M09, M10 and M16 concern only the ESP 2014
preprint. We have not checked the corresponding pages of the
published version in Math.\ Z.\ 288 (2018)~\cite{ESP18}.

\subsection{One residue can contain several exponents}
Our v2 comparison~\cite{B3b} reconstructs Planitzer's listing.
For $b=5$, the class $118\bmod651$ has a single surviving
exponent residue, yet $78238=113+5^7=78233+5$. Giving the whole
first moment as support in such classes bypasses a pair term.
Restoring those terms changes the base-five calculation from
$0.0817021$ to $0.0793698$. Both retain the printed $0.6601$,
which is too small as an upper bound for $C_2$. For base ten our
$0.05615393$ falls below the printed $0.056825$. The replay
diagnoses the calculation without determining the truth of each
printed lower bound.

\section{Upper density and the complement}
Chen's sparse-set theorem~\cite{ChenSparse} and Radomskii's bounds
for sums of two sequences~\cite{Rad25} illustrate how the support
depends on the choice of summands. For multiplicity, Chen and Ding
prove unboundedness for primes plus any infinite set of positive
integers~\cite{CD22} and give quantitative bounds under growth
conditions~\cite{CD23} (M18).
For Erd\H{o}s's $7629217\bmod11184810$ each positive exponent
forces a divisor among $3,5,7,13,17,241$~\cite{M03,Cor50,L02}. The difference
could still equal that prime. Testing equality modulo the entire
modulus eliminates this exception. We checked all 48 distinct
progressions of Chen, Dai and Li over the 24 exponents of the
period on the odd part. They contribute $48/11184810$ to the lower
density of missing odds measured among all integers. Minimality
and classification are separate parts of their argument.
Yong-Gao Chen~\cite[Theorems 1.1, 1.3 and 1.5]{ChenU} also gives
the 48 classes, proves minimality even for quasi-nonrepresentable
progressions, and shows that the odd complement $U$ cannot be a
finite union of progressions plus a set of density zero.
X.-G.~Sun~\cite{Sun10} characterises progressions containing
a positive proportion of represented terms. In particular, every
progression of odd numbers entirely avoiding these sums comes from
covering congruences.

\paragraph{A signed progression.}
Sun~\cite[p.~998]{Sun00}, as quoted by Sun and
Le~\cite[p.~183]{A05} and
\href{https://github.com/lefttosolve2/open-math-agents/issues/171264}{open-math-agents \#171264},
gives a progression for excluding $\pm2^a\pm p^\alpha$ with residue
$A=47867742232066880047611079$ and printed modulus
$M=66483034025018711639862527490$.\footnote{Sun~\cite[p.~7]{Sun04}
gives the corrected modulus $66483084961588510124010691590$ in 2004.
Bell, Lawson, Pritchard and Yasaki identify the misprint and give
the correction on 2 November 2017~\cite[p.~12, footnote~1]{Bell17}.
They retain the note in v2~\cite[p.~8, footnote~1]{Bell19}.
Later discussion appears in
\href{https://github.com/lefttosolve2/open-math-agents/issues/171264}{\#171264}
and \href{https://github.com/lefttosolve2/open-math-agents/issues/171410}{\#171410}.
The second term of the printed progression already gives a counterexample.
SymPy's \texttt{isprime} returns true for
$A+M-2^9=66530901767250778519910138057$.
For $A+33M=2^5+p$, the companion gives a Lucas certificate for
$p=2193987990567849550995511018217$.}
For the corrected modulus, each of $A-2^a$ and $A+2^a$ shares
an odd prime factor with the modulus for every $a\bmod720$. This check alone does not exclude equality with a power of the shared prime.

\subsection{Capping class counts}
Class $a$ modulo odd $\ell$ contains at most $x/(2\ell)+O(1)$
odd integers up to $x$. The first moment gives another ceiling, so
\[
 \upper A_2\le\sum_{a\bmod\ell}
 \min\left\{\frac1{2\ell},\frac{s_a}{P\varphi(\ell)\log 2}\right\}.
\]
At $\ell=23205$, $P=24$. Habsieger--Roblot's printed counts,
which we reproduce, are $0$, $48$, $720$ and $320$ for classes with zero through
three survivors, respectively.
Even with no empty class the cap improves the bound~\cite{L03}.
The minimum of a constant and a linear function is concave, so
averaging first can weaken the estimate.

Later certificates group classes by survivor count and average
additional primes conditionally. When orders share factors, the
exponent residues must agree modulo their common divisor. A
profile retains counts by exponent residue before averaging, so
two classes with the same total can respond differently to a new
prime. U19 and U22 reuse a 35-prime histogram in the independent
replays. Our U23 retains a profile modulo four over 400 units.
The exact upper comparison is
$141020067608644857/2^{58}<0.48926165$~\cite{U01,L21,U11}.
Missing odds thus have lower density greater than $0.01073835$
among all integers, or $0.02147670$ among odds. The Lean example
U24 covers a single-prime reduction~\cite{U24}.

\section{Bases, recurrences and several shifts}
\subsection{Integer and real bases}
Prime divisors of $b$ exclude residue zero apart from exceptional
primes. Those of $b-1$ similarly exclude one, giving the elementary
B rows~\cite{U20}. As $b$ grows, Gugg and Ledoan sandwich the
densities between $1/(\log b+O((\log\log b)^2))$ and $1/\log b$
\cite{L01}. Their ratio tends to one. For small fixed bases the
orders and prime factors of a particular modulus matter.

For an increasing sequence $a_k\mid a_{k+1}$, Erd\H{o}s's
criterion for positive lower density of $p+a_k$ is that
$\log a_k=O(k)$ and $\sup_k\sum_{d\mid a_k}1/d$ be
finite~\cite{M03,A19}.

For $\lfloor y^k\rfloor$, Ding's almost-everywhere lower estimate
G05 uses a source-specific constant unrelated to the twin-prime
product. For the golden ratio, the trace of a power is an integer
and its conjugate has alternating sign and absolute value below one.
Thus the floor is a Lucas number or one less. This permits a modular
obstruction and the upper bound $1937/1938$, together with positive
lower density~\cite{G05}. The general lower bound $x^{1-\eta}$ on
the exceptional count for each $\eta>0$ still allows density zero.

\subsection{Recurrences}
Fibonacci and Lucas supports have logarithmic counting functions.
The recurrence results give positive lower densities, while
simultaneous missing progressions demonstrate a common obstruction
\cite{Lee,F01,F08}. The $0.143$ estimate concerns one through 37
representations~\cite{F04}. Uniqueness has a separate attribution
\cite{F05,M18}. For $p+F_{a^2}+F_{b^2}$ Xu and Chen use
$0\le a\le b$ and give positive proportions for zero, one and
multiple representations. To check their finite question we started
with the prime bitset and took successive unions of its translates
by $0,1,3,34,987,75025,14930352$. These are all the square-index
Fibonacci values through $10^8$. Five terms miss precisely
$12877723,13445485,14542811$ on $[2,10^8]$ and six cover that
interval. The union counts support only. The multiplicity peaks
in M18 follow from Chen and Ding~\cite{CD23}, as applied in~\cite{M18}.

\subsection{Sums of shifts}
For $p+\sum_i2^{\lfloor k_i^{r_i}\rfloor}$ with $r_i>0$, put
$\sigma=\sum_i1/r_i$. At most $O((\log x)^\sigma)$ exponent
tuples contribute. Multiplication by $\pi(x)$ proves density zero
for $\sigma<1$. At and above the threshold Chen and Xu~\cite{CX24}
prove positive lower density when at least one $r_i$ is integral (A19).
Ding and Zhai remove this restriction (A20)~\cite{A19}. For integer $r_i$, Chen distinguishes
relative uniqueness tending to one among represented odds below
the threshold from positive proportions of arbitrarily high fixed
multiplicity above it~\cite{A21}. Counting prime and shift
decompositions can identify different tuples, including permutations.
At $\sigma=1$ with positive integer $r_i$, Yan~\cite[Corollary~1.2]{Yan} proves positive lower
density for at least $m$ distinct prime-plus-shift decompositions
for each fixed $m$ (A39). This can coexist with positive-density uniqueness
for square exponents~\cite{A17,A18}. Xu and Chen~\cite{A18a} also
study the integers omitted in this case (A18a). Ding and Li~\cite[Theorems
1.1 and 2.2]{DL} give unconditional higher-moment estimates
for $r_i\ge1$ and $\sigma\ge1$.
Their positive-density conclusion for simultaneous representations
at distance two assumes a uniform Hardy--Littlewood conjecture.
Two unrestricted powers lie above
the threshold. The lower estimates for the missing count in
A09--11~\cite{Crocker,A09} remain sublinear~\cite{A09,A10}. A factorial or a prime
exponent changes the counting function and congruence obstructions
\cite{A13,A14}.

\subsection{Products of powers}
For $\prod b_i^{u_i}$, Radomskii counts exponent tuples
(M15)~\cite{M15}. Even $2^{u_1}4^{u_2}$ depends only on
$u_1+2u_2$, so tuple multiplicity need not measure the number of
distinct shifts.

\subsection{Prime powers}
An odd sum of two prime powers contains a power of two. Higher
odd prime powers add at most $O(\sqrt{x}\log^2 x)$ sums through
$x$. The missing odd sets in A27 therefore have the same lower
and upper densities as for the binary problem. One added value
can still break a progression~\cite{Cohen,A04}. In A30--35, $E_b(x)$
counts exceptions to $p^\alpha+b^k+b^l$ with
$(n,b)=(n-2,b-1)=1$~\cite{A29}.

\subsection{Almost primes}
The sieve relaxation $P_2$ in A23--24 allows primes or products
of two primes, and A24 also allows one. The shifts are respectively
$2^q$ for prime $q$ and $a^a$. The positive-density conclusions
allow the extra factor in the first summand~\cite{A23,A24}.

\subsection{Gaussian primes}
The denominator is the number of lattice points in a disc.
Madritsch and Planitzer obtain $0.000075$ by a number-field
estimate and $0.0029$ by a specialized sieve for the shift
$(1+i)^k$~\cite{G11}. A covering gives positive density of
odd-norm exceptions in the same geometry.

Rieger~\cite{Rieger} treats number fields and Shparlinski and
Weingartner~\cite{SW} work over finite fields with irreducible
polynomials and powers of a fixed polynomial. Radomskii~\cite{Rad}
studies, among other sums, $p+\#E(\mathbb F_\ell)$ for primes
$p,\ell$ and an elliptic curve $E$. The shift counts points on
reductions of a curve.

\section{Numerical models}
Romani's estimate near $0.434$ (N01) precedes the local models
of Del Corso, Del Corso, Dvornicich and Romani~\cite{L02,N02}.
For fixed squarefree $Q$ their surrogate uses local means
$\lambda_m=\gamma_Q(m)/\log 2$. With $Z_m$ Poisson of mean
$\lambda_m$, the model moments and support are respectively
\[
 Q^{-1}\sum_{m\bmod Q}{\mathbb E}Z_m^j,\qquad
 Q^{-1}\sum_{m\bmod Q}(1-e^{-\lambda_m}).
\]
The second expression removes the probability of zero in each
class before averaging. Replacing the surrogate by primes and
passing to a limiting model require additional conjectural steps.
Fits to counts through $2^{48}$ give $0.437641$ and $0.437645$.
The windows in N05 and extrapolations in N06 supply no rigorous
error bounds for either limiting density.

\section{Questions posed in the literature}
These questions follow the cited formulations in our notation.
We make no assertion about their current open status.
\begin{enumerate}
\item Does the binary density exist and does it equal the limiting
local-model value? See Del Corso et al.~\cite[Sections 1--2]{N02}
and problem 45a~\cite{U01}.
\item For the odd exceptions to $p+2^a+2^b$ with positive
exponents, Ding, Sun and Zhao~\cite{A09} attribute to
Erd\H{o}s the question whether some absolute $c_0>0$ satisfies
$N(x)>c_0x$ for all sufficiently large $x$. This asks for positive
lower density. Problem \#9 asks for positive upper density and
allows both exponents to be nonnegative.
\item For every $\varepsilon>0$ does some $1<y<1+\varepsilon$
give positive lower density of exceptions to $p+\lfloor y^k\rfloor$?
Ding~\cite[Conjecture 1.4]{G05}.
\item Xu and Chen~\cite[Problem 1.4]{M18} ask whether some fixed
$r$ allows every $n>1$ to be written $p+\sum_{i=1}^r F_{k_i^2}$
with $k_i\ge0$. The computation in F14 concerns a finite interval.
\item Their Problems 1.5 and 1.6~\cite{M18} ask, for each fixed $m$,
whether the integers with at least $m$ representations as
$p+F_{a^2}+F_{b^2}$, $0\le a\le b$, have positive lower density,
and whether the same holds for $p+F_k$, $k\ge0$.
F13 is a claim for $m=3$ with proof omitted.
\item For $U$, Chen's questions concern the minimum modulus, whether
finitely many progressions suffice up to density zero, and the
remainder after removing \emph{all} progressions contained in $U$
\cite[\S1]{L02}. The minimum is $11184810$ and the finite-union
answer is negative. Does the remainder have positive upper or lower
density~\cite[Problem 1.8]{ChenU}?
\end{enumerate}

\subsection{Index to the Erd\H{o}s problems}
Numbers refer to \url{https://www.erdosproblems.com/}. A dash means that we
give no verdict here.
\begin{center}\small
\begin{tabular}{@{}rp{.55\linewidth}p{.30\linewidth}@{}}
\toprule
Number & Question or connection & Resolution\\\midrule
9 & Positive upper density of odd exceptions to $p+2^k+2^\ell$, $k,\ell\ge0$ & ---\\
10 & Coverage by a prime and a bounded number of powers (A12) & ---\\
11 & A squarefree summand and a power of two for large odd integers & ---\\
16 & Is $U$ one progression up to density zero? See Question~6 and A38 & No, Chen~\cite{ChenU}\\
205 & $2^k+m$ with a growing allowance for $\Omega(m)$ & ---\\
236 & Is the binary representation count $o(\log n)$? (M04) & ---\\
237 & Unbounded multiplicity for $p+A$ when $A(x)\gg\log x$ & Yes, Chen and Ding~\cite{CD22}, even for any infinite $A$\\
244 & Does $p+\lfloor y^k\rfloor$, $k\ge0$, have density $>0$ for every real $y>1$ (G05--09)? & ---\\
851 & Density near one for $2^k+m$ with bounded $\omega(m)$ & Yes, \href{https://www.erdosproblems.com/851}{Price}\\
1142 & All $n-2^k$ prime for $k\ge1$, $2^k<n$ (Vaughan~\cite{Vaughan}) & ---\\
\bottomrule
\end{tabular}
\end{center}
Here $\Omega$ counts factors with multiplicity and $\omega$ counts
distinct primes. For finite comparisons, \url{https://oeis.org/A006285}
lists odd exceptions and \url{https://oeis.org/A109925} counts
prime differences, including exponent zero.

\clearpage
\section{Inputs and reproducibility}
A citation marked \emph{via} records indirect evidence.
We use the ESP preprint, the v2 transcription of Planitzer, and
abstracts for several recurrence results. Eleven Planitzer table
values are outside this inventory. Historical comparisons and
analytic results are trusted, unchecked except for the scopes
specified here. The order-series enclosures come from the cited
releases. We use Dirichlet's theorem and the prime number theorem
in fixed progressions without reproving them.

For the period-24 replay we take the upper row of ESP Table 1
in divisor order $1,2,3,4,6,8,12,24$, namely
\[
 (1.01609,1.04568,1.02545,1.06517,1.08269,1.06864,1.12771,1.14370).
\]
These bounds, the Chen--Sun tail estimate (ESP Lemma~1),
the upper input $C_2<0.66016181584686958$
from our v2 paper and the enclosure
$0.693147180559945309<\log 2<0.693147180559945310$
are trusted, unchecked. We reconstruct the histogram and use
integer arithmetic, rounding each mask contribution down to a
multiple of $10^{-18}$. M10 assumes M16. We take the A02
progressions as printed and the project 29 manifests at commit
43d4da9 as data. Trial division and successive modular
multiplication check primality, uniqueness, order and period
constraints for all seven files. The numerical convolutions
are outside this replay.

The \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results}{results archive}
(DLR, 6b7e2b7) links the earlier checks. RC versions 1.0 and 1.1
cover historical obstructions, 1.2 and 1.3 the binary endpoints,
and 1.4 and 1.5 the five-base computations. Two final evaluators
on the same lower cells do not independently construct those cells.
The U19 and U22 checks reuse the original histogram. The L14 and
L16 archive script checks data files, with the separate arithmetic
reported in the accompanying note. Replaying our own releases
checks reproducibility. The survey's new Rust checks are separate
implementations of the indicated finite steps. \par\noindent Computational companion: \par\noindent\companion.

\paragraph{Conflict of interest.} The author contributed the bounds
and certificates marked as his own and evaluates them in this survey.

\section*{Use of AI}
Under the author's direction, OpenAI's Codex helped implement and
run the arithmetic checks, organize the inventory and draft this
survey. OpenAI GPT-6.3 Astra (Codex) and Anthropic Claude (Opus)
provided referee and critic passes. The author takes responsibility for the content.

\clearpage
\appendix
\section{Master table}\label{catalogue}
Densities use all positive integers unless marked relative, Gaussian
densities use discs. A count or moment retains its displayed scale.
The first column gives direction and evidence status.
\emph{Proved} records an unconditional result as reported.
For L06, \emph{proved (as reported)} leaves dependence on R01 unchecked.
\emph{Conditional} requires extra hypotheses, and \emph{numerical}
denotes an experiment or model. A \emph{compromised} argument uses
a failed premise, \emph{refuted} marks a false input, and
\emph{disputed} flags an unresolved issue or conflicting evidence. The second
uses plain-text powers (caret), indices (underscore) and iterated logs
in growth estimates. The third cites the evidence consulted, including
secondary reports and abstracts. The last gives method, check and
qualifications in italics. A dash means no check located. An author
replay, quotation or comparison carries no independent verification
beyond what is stated. Bold verdicts describe finite checks documented in the
companion log at\par\noindent\companion.

\begingroup\footnotesize\raggedright
\setlength{\tabcolsep}{3pt}
\setlength{\emergencystretch}{2em}

\newsavebox{\entrybox}
\newcommand{\rowbox}[1]{\begin{tabular}{@{}*{1}{>{\raggedright\arraybackslash}p{.136\linewidth}}>{\raggedright\arraybackslash}p{.255\linewidth}>{\raggedright\arraybackslash}p{.228\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}@{}}#1\end{tabular}}
\newcommand{\heading}{\noindent\rowbox{\toprule Row & Set or statistic and result & Attribution and source & Method and verification \\ \midrule}\par\nobreak}
\newcommand{\entry}[1]{%
  \sbox{\entrybox}{\rowbox{#1\\[3pt]\hline}}%
  \ifdim\dimexpr\pagetotal+\ht\entrybox+\dp\entrybox+10pt\relax>\pagegoal
    \newpage\heading
  \fi
  \noindent\usebox{\entrybox}\par}
\heading
\entry{\textbf{L01}\par lower\par proved & p+\allowbreak{}b\textasciicircum{}k, fixed integer b$\ge$2\par\textbf{>0} & N. Romanoff 1934\par Math. Ann. via Thm 1 \cite{L01} & Second moment and Cauchy--Schwarz\par ---}
\entry{\textbf{L02}\par lower\par proved & C45\par\textbf{>0.0868} & Y.G. Chen \& X.G. Sun 2004\par JNT via \S{}1 \cite{L02} & Global second moment\par --- \emph{ESP introduction gives 0.0869, use conservative 45a value}}
\entry{\textbf{L03}\par lower\par proved & C45\par\textbf{>0.0933} & Habsieger \& Roblot 2006\par Acta Arith. Thm 1 \cite{L03} & Refined pair count, halve 0.1866\par ---}
\entry{\textbf{L04}\par lower\par compromised & C45\par\textbf{$\ge$0.09368} & J. Pintz 2006\par Acta Math. Hung. abstract \cite{L04} & Pair sieve\par Habsieger \& Sivak-Fischler flagged sieve \emph{Wu proof incomplete as cited, also R01. ESP quotes 0.09367}}
\entry{\textbf{L05}\par lower\par compromised & C45\par\textbf{>0.093626} & Pintz, sieve adjustment reported by ESP 2006/\allowbreak{}2010\par via ESP \S{}1 \cite{L05} & Replace sieve input\par Eriksson audit \emph{R01 remains. 45a rounds down to 0.0936}}
\entry{\textbf{L06}\par lower\par proved (as reported) & C45\par\textbf{>0.09322} & G. L\"u 2007\par via \S{}1 \cite{L02} & Moment estimate, details indirect\par --- \emph{R01 dependence unchecked}}
\entry{\textbf{L07}\par lower\par disputed & C45\par\textbf{>0.0936275} & Habsieger \& Sivak-Fischler 2010\par Arch. Math., value via ESP \S{}1 \cite{L05} & Effective sieve\par --- \emph{Abstract does not specify the order-series estimate. Sieve improvement alone leaves R01 unresolved.}}
\entry{\textbf{L08}\par lower\par proved & C45\par\textbf{$\ge$0.107648} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 1. Published version Math. Z. 288 (2018) not checked \cite{L05} & Class moments modulo 2\textasciicircum{}24$-$\allowbreak{}1\par \textbf{confirmed} 16401 masks, downward sum 0.10788858\allowbreak{}20324734\allowbreak{}64 given ESP sums. Johnston \& Trudgian recomputation L09 \emph{Eriksson marks R01, ESP preprint uses its own sums. See audit}}
\entry{\textbf{L09}\par lower\par proved & C45\par\textbf{$\ge$0.10788} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, \S{}3. Published version Math. Z. 288 (2018) not checked \cite{L05} & Same computation as L08, stronger text value\par \textbf{confirmed} 16401 masks, downward sum 0.10788858\allowbreak{}20324734\allowbreak{}64 given ESP sums. Johnston \& Trudgian (2), n.2 \emph{Eriksson marks R01, ESP preprint uses its own sums. See audit}}
\entry{\textbf{L10}\par lower\par conditional & C45\par\textbf{$\ge$0.110114} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Remark 1. Published version Math. Z. 288 (2018) not checked \cite{L05} & Assume class sieve 7.8209\par --- \emph{Extension unverified, see L08}}
\entry{\textbf{L11}\par lower\par compromised & C45\par\textbf{$\ge$0.10695} & Johnston \& Trudgian 2026\par arXiv \S{}4.1 \cite{L11} & Pintz method with Lichtman input\par Eriksson and Salavatov flag R01 \emph{At R03 upper end the expression falls by about 0.00001119}}
\entry{\textbf{L12}\par lower\par conditional & C45\par\textbf{0.11011} & Johnston \& Trudgian 2026\par arXiv \S{}4.2 final paragraph \cite{L11} & Hypothetical class and total 7.8209\par Tomar comparison T16 \emph{Unproved class extension}}
\entry{\textbf{L13}\par lower\par conditional & C45\par\textbf{0.12532} & Johnston \& Trudgian 2026\par arXiv \S{}4.2 final paragraph \cite{L11} & Hypothetical class and total 6.7814\par Tomar comparison T15 \emph{Global input alone insufficient}}
\entry{\textbf{L14}\par lower\par compromised & C45\par\textbf{$\ge$0.110825} & T.S. Tomar 2026\par Hexagon v2 Thm 1.1 \cite{L14} & Period 27720, class moments, sieve 8\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-lower-verify-tomar-giraudin}{Salavatov replays note v2, DLR files only, 0.11082573\allowbreak{}86731} \emph{R01, Lean assumes inputs}}
\entry{\textbf{L15}\par lower\par compromised & C45\par\textbf{$\ge$0.119178} & T.S. Tomar 2026\par Hexagon v2 Thm 1.2 \cite{L14} & Also assumes uniform pair bound 6.7814\par Author Lean with hypotheses \emph{R01 even under sieve hypothesis}}
\entry{\textbf{L16}\par lower\par compromised & C45\par\textbf{$\ge$0.11096505} & D.N. Giraudin 2026\par Hexagon v1 \cite{L16} & Change modulus to $\ell$E, keep period\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-lower-verify-tomar-giraudin}{Salavatov replays note v2, DLR files only, 4128 sums, 0.11096505\allowbreak{}14647637} \emph{R01, see T17}}
\entry{\textbf{L17}\par lower\par proved & C45\par\textbf{$\ge$0.111362} & L. Eriksson 2026\par AIRR v1 Tier 1 \cite{L17} & 71 primes, split modulo 4, Jensen, sieve 8\par Author rational 0.11136241\allowbreak{}5425114, distinct stronger L21}
\entry{\textbf{L18}\par lower\par conditional & C45\par\textbf{$\ge$0.111984} & L. Eriksson 2026\par AIRR Tier 2a \cite{L18} & Uniform Chen 7.8342 plus local 8\par ---}
\entry{\textbf{L19}\par lower\par conditional & C45\par\textbf{$\ge$0.112043} & L. Eriksson 2026\par AIRR Tier 2b \cite{L18} & Uniform Wu 7.8209 plus local 8\par ---}
\entry{\textbf{L20}\par lower\par conditional & C45\par\textbf{$\ge$0.119630} & L. Eriksson 2026\par AIRR Tier 3 \cite{L18} & Uniform Lichtman/\allowbreak{}JT 6.7814 plus local 8\par ---}
\entry{\textbf{L21}\par lower\par proved & C45\par\textbf{$\ge$0.11140885} & R. Salavatov 2026 \textbf{(ours)}\par Hexagon Thm 3 \cite{L21} & Eriksson modulus, divisor weights, separate tail, sieve 8\par \href{https://github.com/fortunto2/romanoff-c45/tree/v1.5.0/certs/c45-lower}{RC v1.5.0 certs/\allowbreak{}c45-lower, two final evaluators} (paper \doi{25206004}, archive \cite{U11})}
\entry{\textbf{R01}\par upper\par refuted & R$_0$\par\textbf{<1.93656 from C$_0$R$_0$<1.27844210\allowbreak{}41} & Pintz, quoted by Platt \& Trudgian 2006/\allowbreak{}2015\par Lemma 2$''$ via JNT 153 p.55 \cite{R01} & Odd squarefree order series\par Eriksson >1.93666604\allowbreak{}6253, independently RC v1.3.0 \emph{False, not a rounding convention}}
\entry{\textbf{R02}\par estimate\par proved & R$_0$\par\textbf{1.93667736\allowbreak{}7451 < R$_0$ < 1.93683295\allowbreak{}5} & L. Eriksson 2026\par AIRR \cite{L18} & Directed rounding and interval tail\par RC confirms failure of R01, not both endpoints}
\entry{\textbf{R03}\par estimate\par proved & R$_0$\par\textbf{1.93667491\allowbreak{}03 < R$_0$ < 1.93677862\allowbreak{}62} & R. Salavatov 2026 \textbf{(ours)}\par Hexagon Thm 2 \cite{L21} & Order sum and bounded remainder\par RC v1.3.0}
\entry{\textbf{U01}\par upper\par proved & C45\par\textbf{$\le$1/\allowbreak{}2} & Elementary ---\par 45a \cite{U01} & Parity, p=2 negligible\par ---}
\entry{\textbf{U02}\par upper\par proved & C45\par\textbf{<1/\allowbreak{}2} & van der Corput 1950\par Simon Stevin via \S{}1 \cite{L02} & Excluded odd integers\par ---}
\entry{\textbf{U03}\par upper\par proved & C45\par\textbf{$\le$1/\allowbreak{}2$-$\allowbreak{}1/\allowbreak{}11184810} & P. Erd\H{o}s 1950\par Summa Brasil. Math. via \S{}1 \cite{L02} & Exclude 7629217 mod 11184810\par Pan \S{}1 and Chen--Dai--Li Thm 1}
\entry{\textbf{U04}\par upper\par proved & C45\par\textbf{$\le$0.4925245} & Habsieger \& Roblot 2006\par Acta Arith. \S{}3 \cite{L03} & M=23205, halve 0.985049\par \textbf{confirmed} bins 0--3 = 0,48,720,320}
\entry{\textbf{U05}\par upper\par proved & C45\par\textbf{<0.49094093\allowbreak{}03984105\allowbreak{}95648007\allowbreak{}8184} & Habsieger \& Roblot 2006\par Acta Arith. \S{}3 \cite{L03} & Halve final odd-normalized bound\par Chen--Dai--Li quote result \emph{45a 0.490941, Thm 1 gives 0.49095}}
\entry{\textbf{U06}\par upper\par proved & C45\par\textbf{<0.49034108\allowbreak{}8858244} & Chen, Dai \& Li 2024\par arXiv Thm 3 \cite{L02} & Finite obstruction histogram\par ---}
\entry{\textbf{U07}\par upper\par proved & C45\par\textbf{<0.49024940\allowbreak{}7811155} & S. Griego 2026\par 45a G2026 \cite{U01} & 36 primes, cluster updates\par Patankar recomputed}
\entry{\textbf{U08}\par upper\par proved & C45\par\textbf{$\le$0.49018006\allowbreak{}3290061} & A. Yoo 2026\par 45a Y2026 \cite{U01} & Base plus order clusters\par Patankar recomputed \emph{45a prose calling this current is stale}}
\entry{\textbf{U09}\par upper\par proved & C45\par\textbf{<0.49017910\allowbreak{}7442766} & J. Clark 2026\par 45a C2026 \cite{U01} & 113 primes, rounded grid\par Author only, 45a minimal check}
\entry{\textbf{U10}\par upper\par proved & C45\par\textbf{<0.48959611\allowbreak{}5074071} & V. Patankar 2026\par 45a P2026 \cite{U01} & 49 primes, coprime clusters\par Salavatov matched base histogram per 45a}
\entry{\textbf{U11}\par upper\par proved & C45\par\textbf{<0.48952005\allowbreak{}0199154} & R. Salavatov 2026 \textbf{(ours)}\par RC certs/\allowbreak{}c45-51 \cite{U11} & 51 primes\par Giraudin rebuilt base, see U17, RC v1.5.0 archive}
\entry{\textbf{U12}\par upper\par proved & C45\par\textbf{<0.48950785\allowbreak{}8991149} & R. Salavatov 2026 \textbf{(ours)}\par RC certs/\allowbreak{}c45-52 \cite{U11} & 52 primes\par RC v1.5.0 archive}
\entry{\textbf{U13}\par upper\par proved & C45\par\textbf{<0.48948174\allowbreak{}3486002} & R. Salavatov 2026 \textbf{(ours)}\par 45a S2026 \cite{U01} & 54 primes, truncated histogram\par RC v1.0.0, Patankar matched 39 digits}
\entry{\textbf{U14}\par upper\par proved & C45\par\textbf{<0.48947381\allowbreak{}8147233} & V. Patankar 2026\par 45a P2026b \cite{U01} & 57 primes, grouped periods\par Author checker}
\entry{\textbf{U15}\par upper\par proved & C45\par\textbf{<0.48944090\allowbreak{}9905826} & V. Patankar 2026\par 45a P2026c \cite{U01} & 59 primes, +\allowbreak{}331 and 673\par Author twice from same histogram}
\entry{\textbf{U16}\par upper\par proved & C45\par\textbf{<0.48943934\allowbreak{}1500339} & R. Salavatov 2026 \textbf{(ours)}\par 45a S2026b \cite{U01} & 60 primes, +\allowbreak{}2731\par RC v1.1.0}
\entry{\textbf{U17}\par upper\par proved & C45\par\textbf{<0.48941933\allowbreak{}3025262} & D.N. Giraudin 2026\par Hexagon v1 \cite{U17} & Average on rebuilt 51-prime input\par ---}
\entry{\textbf{U18}\par upper\par proved & C45\par\textbf{<0.48935615\allowbreak{}7186869} & D.N. Giraudin 2026\par Hexagon Thm 1 \cite{U17} & Average primes below 200000 on Patankar 59\par ---}
\entry{\textbf{U19}\par upper\par proved & C45\par\textbf{<0.48935513\allowbreak{}0049283} & InfinitySpeed 2026\par RC issue 1 via README \cite{U11} & 35-prime histogram, primes below 10\textasciicircum{}6\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-verify-infinityspeed}{Salavatov DLR InfinitySpeed 0.48935511\allowbreak{}64271315\allowbreak{}1 with own grid}}
\entry{\textbf{U20}\par upper\par proved & C45\par\textbf{<0.4923420} & A. LaVerdi 2026\par GitHub project 29 SC \cite{U20} & 1520 primes\par \textbf{confirmed} 1520 primes, T0=13860, max order 6652, 0 duplicates or order failures. Author tests}
\entry{\textbf{U21}\par upper\par proved & C45\par\textbf{<0.48935474} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & 10524 primes\par \textbf{confirmed} 10524 primes, T0=12252240, max order 40234, 0 duplicates or order failures. Author tests}
\entry{\textbf{U22}\par upper\par proved & C45\par\textbf{<0.48935468} & A. LaVerdi 2026\par 45a LaV2026 \cite{U01} & Translation orbits, Jensen, 21270 primes\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-verify-laverdi}{Salavatov RC 693e395 and DLR LaVerdi $\le$0.48935465\allowbreak{}44562364\allowbreak{}8}}
\entry{\textbf{U23}\par upper\par proved & C45\par\textbf{<0.48926165} & R. Salavatov 2026 \textbf{(ours)}\par Hexagon Thm 1 \cite{L21} & Mod 4 profile, 400 units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-romanoff-upper}{RC v1.2.0 and DLR upper, exact numerator 14102006\allowbreak{}76086448\allowbreak{}57 over 2\textasciicircum{}58}}
\entry{\textbf{U24}\par upper\par proved & C45\par\textbf{$\le$0.4925} & R. Salavatov 2026 \textbf{(ours)}\par GitHub Lean \cite{U24} & Single-prime units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-romanoff-profile-lean}{romanoff-profile-lean 6e2dc14, kernel reduction} \emph{Does not prove U23}}
\entry{\textbf{U25}\par upper\par proved & C45\par\textbf{$\le$1/\allowbreak{}2$-$\allowbreak{}1/\allowbreak{}(2\textasciicircum{}241$\cdot$\allowbreak{}3$\cdot$\allowbreak{}5$\cdot$\allowbreak{}7$\cdot$\allowbreak{}13$\cdot$\allowbreak{}17$\cdot$\allowbreak{}241)} & Erd\H{o}s as reported by Kalmynin \& Konyagin 1950/\allowbreak{}2026\par Chebyshevskii Sb. abstract, historical attribution \cite{U25} & Weaker AP consequence\par Follows from U03 \emph{Modulus differs from Pan. Same abstract attributes 0.490491 to HR, inconsistent with U05}}
\entry{\textbf{B3a}\par upper\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{$\le$1/\allowbreak{}3} & Elementary ---\par Project 29 \cite{U20} & Remove forbidden residues modulo primes dividing b(b$-$\allowbreak{}1)\par RC v1.4.0 small controls}
\entry{\textbf{B3b}\par lower\par disputed & p+\allowbreak{}3\textasciicircum{}k\par\textbf{0.073588} & S. Planitzer 2015\par TU Graz MSc Table 5.1 via v2 remark \cite{B3b} & Modulus b\textasciicircum{}12$-$\allowbreak{}1\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{Salavatov RC v1.4.0 reproduces truncated listing} \emph{C$_0$=0.6601 too low for upper rounding}}
\entry{\textbf{B3c}\par estimate\par numerical & p+\allowbreak{}3\textasciicircum{}k\par\textbf{$\approx$0.0735888} & R. Salavatov 2026 \textbf{(ours)}\par v2 comparison remark \cite{B3b} & Planitzer inputs with all pair terms\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0 float replay} \emph{Diagnostic only}}
\entry{\textbf{B3d}\par upper\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{<0.3332490} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & Base-dependent obstruction\par \textbf{confirmed} 1518 primes, T0=13860, max order 6822, 0 duplicates or order failures. Author tests, RC comparison only}
\entry{\textbf{B3e}\par lower\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{$\ge$0.07475736} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 lower table via DLR \cite{B3e} & Class sieve with F\_b and order tail\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B3f}\par upper\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{<0.33321556} & R. Salavatov 2026 \textbf{(ours)}\par GitHub v1 \cite{B3e} & Scalar averaging\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B3g}\par upper\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{<0.33318803} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Same units, m=12 profile\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B3h}\par upper\par proved & p+\allowbreak{}3\textasciicircum{}k\par\textbf{<0.33318800} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Paired units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B5a}\par upper\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{$\le$2/\allowbreak{}5} & Elementary ---\par Project 29 \cite{U20} & Remove forbidden residues modulo primes dividing b(b$-$\allowbreak{}1)\par RC v1.4.0 small controls}
\entry{\textbf{B5b}\par lower\par disputed & p+\allowbreak{}5\textasciicircum{}k\par\textbf{0.081702} & S. Planitzer 2015\par TU Graz MSc Table 5.1 via v2 remark \cite{B3b} & Modulus b\textasciicircum{}6$-$\allowbreak{}1\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{Salavatov RC v1.4.0 reproduces truncated listing} \emph{C$_0$=0.6601 too low for upper rounding, singleton shortcut changes result}}
\entry{\textbf{B5c}\par estimate\par numerical & p+\allowbreak{}5\textasciicircum{}k\par\textbf{$\approx$0.0793698} & R. Salavatov 2026 \textbf{(ours)}\par v2 comparison remark \cite{B3b} & Planitzer inputs with all pair terms\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0 float replay} \emph{Diagnostic only}}
\entry{\textbf{B5d}\par upper\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{<0.3735175} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & Base-dependent obstruction\par \textbf{confirmed} 1523 primes, T0=13860, max order 6736, 0 duplicates or order failures. Author tests, RC comparison only}
\entry{\textbf{B5e}\par lower\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{$\ge$0.08183368} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 lower table via DLR \cite{B3e} & Class sieve with F\_b and order tail\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B5f}\par upper\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{<0.37274159} & R. Salavatov 2026 \textbf{(ours)}\par GitHub v1 \cite{B3e} & Scalar averaging\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B5g}\par upper\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{<0.37249152} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Same units, m=12 profile\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B5h}\par upper\par proved & p+\allowbreak{}5\textasciicircum{}k\par\textbf{<0.37249070} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Paired units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B6a}\par upper\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{$\le$4/\allowbreak{}15} & Elementary ---\par Project 29 \cite{U20} & Remove forbidden residues modulo primes dividing b(b$-$\allowbreak{}1)\par RC v1.4.0 small controls}
\entry{\textbf{B6b}\par lower\par disputed & p+\allowbreak{}6\textasciicircum{}k\par\textbf{0.057118} & S. Planitzer 2015\par TU Graz MSc Table 5.1 via v2 remark \cite{B3b} & Modulus b\textasciicircum{}6$-$\allowbreak{}1\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{Salavatov RC v1.4.0 reproduces truncated listing} \emph{C$_0$=0.6601 too low for upper rounding, singleton shortcut changes result}}
\entry{\textbf{B6c}\par estimate\par numerical & p+\allowbreak{}6\textasciicircum{}k\par\textbf{$\approx$0.0570216} & R. Salavatov 2026 \textbf{(ours)}\par v2 comparison remark \cite{B3b} & Planitzer inputs with all pair terms\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0 float replay} \emph{Diagnostic only}}
\entry{\textbf{B6d}\par upper\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{<0.2624690} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & Base-dependent obstruction\par \textbf{confirmed} 1522 primes, T0=13860, max order 7018, 0 duplicates or order failures. Author tests, RC comparison only}
\entry{\textbf{B6e}\par lower\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{$\ge$0.05775533} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 lower table via DLR \cite{B3e} & Class sieve with F\_b and order tail\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B6f}\par upper\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{<0.26225350} & R. Salavatov 2026 \textbf{(ours)}\par GitHub v1 \cite{B3e} & Scalar averaging\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B6g}\par upper\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{<0.26222183} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Same units, m=12 profile\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B6h}\par upper\par proved & p+\allowbreak{}6\textasciicircum{}k\par\textbf{<0.26222067} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Paired units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B7a}\par upper\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{$\le$2/\allowbreak{}7} & Elementary ---\par Project 29 \cite{U20} & Remove forbidden residues modulo primes dividing b(b$-$\allowbreak{}1)\par RC v1.4.0 small controls}
\entry{\textbf{B7b}\par lower\par disputed & p+\allowbreak{}7\textasciicircum{}k\par\textbf{0.060297} & S. Planitzer 2015\par TU Graz MSc Table 5.1 via v2 remark \cite{B3b} & Modulus b\textasciicircum{}6$-$\allowbreak{}1\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{Salavatov RC v1.4.0 reproduces truncated listing} \emph{C$_0$=0.6601 too low for upper rounding}}
\entry{\textbf{B7c}\par estimate\par numerical & p+\allowbreak{}7\textasciicircum{}k\par\textbf{$\approx$0.0602978} & R. Salavatov 2026 \textbf{(ours)}\par v2 comparison remark \cite{B3b} & Planitzer inputs with all pair terms\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0 float replay} \emph{Diagnostic only}}
\entry{\textbf{B7d}\par upper\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{<0.2847725} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & Base-dependent obstruction\par \textbf{confirmed} 1523 primes, T0=13860, max order 6976, 0 duplicates or order failures. Author tests, RC comparison only}
\entry{\textbf{B7e}\par lower\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{$\ge$0.06132869} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 lower table via DLR \cite{B3e} & Class sieve with F\_b and order tail\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B7f}\par upper\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{<0.28465771} & R. Salavatov 2026 \textbf{(ours)}\par GitHub v1 \cite{B3e} & Scalar averaging\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B7g}\par upper\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{<0.28460746} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Same units, m=12 profile\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B7h}\par upper\par proved & p+\allowbreak{}7\textasciicircum{}k\par\textbf{<0.28460728} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Paired units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B10a}\par upper\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{$\le$4/\allowbreak{}15} & Elementary ---\par Project 29 \cite{U20} & Remove forbidden residues modulo primes dividing b(b$-$\allowbreak{}1)\par RC v1.4.0 small controls}
\entry{\textbf{B10b}\par lower\par disputed & p+\allowbreak{}10\textasciicircum{}k\par\textbf{0.056825} & S. Planitzer 2015\par TU Graz MSc Table 5.1 via v2 remark \cite{B3b} & Modulus b\textasciicircum{}6$-$\allowbreak{}1\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{Salavatov RC v1.4.0 reproduces truncated listing} \emph{C$_0$=0.6601 too low for upper rounding, singleton shortcut changes result}}
\entry{\textbf{B10c}\par estimate\par numerical & p+\allowbreak{}10\textasciicircum{}k\par\textbf{$\approx$0.0557802} & R. Salavatov 2026 \textbf{(ours)}\par v2 comparison remark \cite{B3b} & Planitzer inputs with all pair terms\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0 float replay} \emph{Diagnostic only}}
\entry{\textbf{B10d}\par upper\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{<0.2570565} & A. LaVerdi 2026\par GitHub project 29 \cite{U20} & Base-dependent obstruction\par \textbf{confirmed} 1520 primes, T0=2520, max order 6898, 0 duplicates or order failures. Author tests, RC comparison only}
\entry{\textbf{B10e}\par lower\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{$\ge$0.05615393} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 lower table via DLR \cite{B3e} & Class sieve with F\_b and order tail\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk} \emph{Below Planitzer printed figure}}
\entry{\textbf{B10f}\par upper\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{<0.25691972} & R. Salavatov 2026 \textbf{(ours)}\par GitHub v1 \cite{B3e} & Scalar averaging\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.4.0, DLR pbk}}
\entry{\textbf{B10g}\par upper\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{<0.25680454} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Same units, m=12 profile\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{B10h}\par upper\par proved & p+\allowbreak{}10\textasciicircum{}k\par\textbf{<0.25680440} & R. Salavatov 2026 \textbf{(ours)}\par Zenodo v2 table \cite{B3b} & Paired units\par \href{https://github.com/fortunto2/discovery-lab-results/tree/6b7e2b7/results/45a-pbk-bounds}{RC v1.5.0, DLR pbk}}
\entry{\textbf{G01}\par upper\par proved & p+\allowbreak{}b\textasciicircum{}k\par\textbf{$\le$1/\allowbreak{}log b} & Gugg \& Ledoan 2020\par Integers A63 Thm 2 \cite{L01} & Count pairs\par ---}
\entry{\textbf{G02}\par lower\par proved & p+\allowbreak{}b\textasciicircum{}k\par\textbf{$\ge$1/\allowbreak{}(log b+\allowbreak{}O((log log b)\textasciicircum{}2))} & Gugg \& Ledoan 2020\par Integers A63 Thm 2 \cite{L01} & Order series, b$\to$$\infty$\par ---}
\entry{\textbf{G03}\par estimate\par numerical & p+\allowbreak{}2\textasciicircum{}k lower constant c$_1$\par\textbf{$\approx$0.03502762\allowbreak{}66383} & Gugg \& Ledoan 2020\par Integers A63 Table 1 \cite{L01} & Magma k$_0$=239 $\beta$=1.1\par ---}
\entry{\textbf{G04}\par estimate\par numerical & p+\allowbreak{}3\textasciicircum{}k lower constant c$_1$\par\textbf{$\approx$0.01383262\allowbreak{}00012} & Gugg \& Ledoan 2020\par Integers A63 Table 1 \cite{L01} & Magma k$_0$=151 $\beta$=1.2\par ---}
\entry{\textbf{G05}\par lower\par proved & p+\allowbreak{}floor(y\textasciicircum{}k), almost every real y>1\par\textbf{$\ge$1/\allowbreak{}(log y+\allowbreak{}9C$_0$/\allowbreak{}$\pi$$^2$)} & Y. Ding 2025/\allowbreak{}26\par arXiv Thm 1.1 \cite{G05} & Metric second moment\par --- \emph{C$_0$ unspecified here, not twin-prime constant}}
\entry{\textbf{G06}\par lower\par proved & p+\allowbreak{}floor($\varphi$\textasciicircum{}k), golden ratio\par\textbf{>0} & Y. Ding 2025/\allowbreak{}26\par arXiv Thm 1.2 \cite{G05} & Recurrence comparison\par ---}
\entry{\textbf{G07}\par upper\par proved & p+\allowbreak{}floor($\varphi$\textasciicircum{}k), golden ratio\par\textbf{$\le$1937/\allowbreak{}1938} & Y. Ding 2025/\allowbreak{}26\par arXiv Thm 1.2 \cite{G05} & Residue obstruction\par ---}
\entry{\textbf{G08}\par lower\par proved & p+\allowbreak{}floor(y\textasciicircum{}k), algebraic integer y>1, other conjugates of modulus $\le$1\par\textbf{>0} & Ballot \& Luca, via Ding 2025/\allowbreak{}26\par Ding Thm 1.3, lower half \cite{G05} & Trace recurrence\par ---}
\entry{\textbf{G09}\par upper\par proved & Same algebraic family as G08\par\textbf{<1} & Y. Ding 2025/\allowbreak{}26\par arXiv Thm 1.3 \cite{G05} & Modular exclusion\par ---}
\entry{\textbf{G10}\par lower\par proved & Missing p+\allowbreak{}floor(y\textasciicircum{}k), each fixed y>1\par\textbf{$\ge$x\textasciicircum{}(1$-$\allowbreak{}$\eta$) eventually for every $\eta$>0} & Y. Ding 2025/\allowbreak{}26\par arXiv Thm 1.5 \cite{G05} & Exceptional count\par --- \emph{Does not imply positive density}}
\entry{\textbf{G11}\par lower\par proved & Gaussian $\pi$+\allowbreak{}(1+\allowbreak{}i)\textasciicircum{}k in discs\par\textbf{$\ge$0.000075} & Madritsch \& Planitzer 2015\par arXiv after Thm 2 \cite{G11} & General number field estimate\par ---}
\entry{\textbf{G12}\par lower\par proved & Gaussian $\pi$+\allowbreak{}(1+\allowbreak{}i)\textasciicircum{}k in discs\par\textbf{$\ge$0.0029} & Madritsch \& Planitzer 2015\par arXiv Thm 2 \cite{G11} & Specialized sieve\par ---}
\entry{\textbf{G13}\par lower\par proved & Odd norm Gaussian exceptions\par\textbf{>0} & Madritsch \& Planitzer 2015\par arXiv Thm 3 \cite{G11} & Covering congruences\par ---}
\entry{\textbf{G14}\par lower\par disputed & p+\allowbreak{}3\textasciicircum{}k\par\textbf{$\ge$0.0012596} & Gugg \& Ledoan 2003\par Unpublished via Planitzer quoted in v2 \S{}Prior work \cite{B3b} & Indirect historical value only\par --- \emph{Indirect only, not known false. Separate 2020 result G04}}
\entry{\textbf{G15}\par estimate\par numerical & p+\allowbreak{}3\textasciicircum{}k, Planitzer modulus\par\textbf{$\approx$0.0736779} & R. Salavatov 2026 \textbf{(ours)}\par v2 remark \cite{B3b} & New evaluation of same modulus\par RC v1.4.0}
\entry{\textbf{G16}\par estimate\par numerical & p+\allowbreak{}10\textasciicircum{}k, Planitzer modulus\par\textbf{$\approx$0.0557816} & R. Salavatov 2026 \textbf{(ours)}\par v2 remark \cite{B3b} & New evaluation of same modulus\par RC v1.4.0}
\entry{\textbf{M01}\par estimate\par proved & r\_b first moment\par\textbf{$\Sigma$r\_b(n) $\sim$ x/\allowbreak{}log b} & PNT, Romanoff framework 1934\par via Integers \S{}1 \cite{L01} & Count pairs by PNT, discard boundary exponents. Derived here\par Tomar Lemma 3.1 for b=2}
\entry{\textbf{M02}\par upper\par proved & r\_b second moment\par\textbf{$\Sigma$r\_b(n)\textasciicircum{}2 $\ll$\_b x} & N. Romanoff 1934\par via (1.5) \cite{M02} & Pair sieve and multiplicative orders\par ---}
\entry{\textbf{M03}\par upper\par proved & r$_2$ moments\par\textbf{$\Sigma$r$_2$(n)\textasciicircum{}j $\ll$\_j x, every fixed positive integer j} & P. Erd\H{o}s 1950\par Summa Brasil. Math. Thm 2 \cite{M03} & Higher correlations\par ---}
\entry{\textbf{M04}\par lower\par proved & r$_2$ peaks\par\textbf{$\gg$log log n infinitely often} & P. Erd\H{o}s 1950\par Thm 1 \cite{M03} & Large mean on selected progressions\par ---}
\entry{\textbf{M05}\par lower\par proved & 1$\le$r$_2$$\le$16\par\textbf{>0} & Chen \& Sun 2004\par via ESP \S{}1 \cite{L05} & Truncate multiplicity\par --- \emph{Positive count interpretation of ESP.}}
\entry{\textbf{M06}\par lower\par proved & 1$\le$r$_2$$\le$15\par\textbf{>0} & Pintz 2006\par via ESP \S{}1 \cite{L05} & Truncate multiplicity\par M10 implies this given M16 \emph{Positive count interpretation of ESP. Original inputs unchecked}}
\entry{\textbf{M07}\par lower\par conditional & 1$\le$r$_2$$\le$3\par\textbf{>0} & Pintz 2006\par via ESP \S{}1 \cite{L05} & Romani density and twin sieve constant 1\par M10 implies this given M16 \emph{Positive count interpretation of ESP.}}
\entry{\textbf{M08}\par upper\par proved & r$_2$ second moment\par\textbf{$\le$2$\cdot$\allowbreak{}5.3636 N/\allowbreak{}(log 2)\textasciicircum{}2 for large N} & Pintz \& Ruzsa 2003\par via HR Lemma 1 \cite{L03} & Bound all equal sums with p$\le$N and k$\le$log$_2$N\par --- \emph{All-pairs count majorizes truncated moment}}
\entry{\textbf{M09}\par upper\par proved & r$_2$$\ge$1 in class H\par\textbf{$\le$X<0.018481 relative} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 2. Published version Math. Z. 288 (2018) not checked \cite{L05} & One exponent class survives\par \textbf{confirmed} first moment (0.01848072\allowbreak{}05640676\allowbreak{}98\ldots{}) \emph{Printed 0.01848 rounds down. Lower 0.01702 conditional on M16}}
\entry{\textbf{M10}\par lower\par conditional & r$_2$=1 in H\par\textbf{$\ge$0.01557 relative} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 2. Published version Math. Z. 288 (2018) not checked \cite{L05} & Subtract pair contribution\par \textbf{confirmed} 0.01557 given M16 \emph{0.01551 with C1 tending to 8}}
\entry{\textbf{M11}\par lower\par proved & r$_2$$\ge$j, any fixed j\par\textbf{>0} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 3. Published version Math. Z. 288 (2018) not checked \cite{L05} & Large mean in class 0 mod 2\textasciicircum{}(k!)$-$\allowbreak{}1\par ---}
\entry{\textbf{M12}\par estimate\par proved & r$_2$ first moment in a mod $\ell$ odd\par\textbf{$\Sigma$r$_2$ $\sim$ s\_a x/\allowbreak{}(P $\varphi$($\ell$) log 2) if s\_a>0, otherwise o(x)} & T.S. Tomar 2026\par Lemma 3.1 \cite{L14} & P=ord\_$\ell$(2), s\_a surviving powers per period\par ---}
\entry{\textbf{M13}\par lower\par proved & r$_2$ in one class, second moment $\le$D times first\par\textbf{support $\ge$ first moment $\times$ max\_\{j$\ge$1\}(2j+\allowbreak{}1$-$\allowbreak{}D)/\allowbreak{}(j(j+\allowbreak{}1))} & T.S. Tomar 2026\par \S{}2 \cite{L14} & Integer convexity\par --- \emph{Independent of false numerical tail}}
\entry{\textbf{M14}\par lower\par proved & p+\allowbreak{}2\textasciicircum{}(2\textasciicircum{}k), x$\le$n<3x, $\ge$c$_1$ log$_3$ x ways\par\textbf{count $\ge$ x exp($-$\allowbreak{}c$_2$(log$_2$ x)\textasciicircum{}2)} & A. Radomskii 2023/\allowbreak{}24\par arXiv after Cor 1.1 \cite{M02} & Prime tuples, iterated logs\par ---}
\entry{\textbf{M15}\par lower\par proved & p+\allowbreak{}$\Pi$b\_i\textasciicircum{}u\_i, d fixed bases $\ge$2\par\textbf{$\ge$c$_1$(log x)\textasciicircum{}(d$-$\allowbreak{}1) representations for $\ge$c$_2$x integers} & A. Radomskii 2026\par arXiv Thm 1.2 \cite{M15} & Correlation bound, count exponent tuples\par ---}
\entry{\textbf{M16}\par upper\par disputed & r$_2$ second moment in H\par\textbf{$\le$1.15705 x/\allowbreak{}(240 $\varphi$(2\textasciicircum{}240$-$\allowbreak{}1) log 2) for large x} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 2 proof. Published version Math. Z. 288 (2018) not checked \cite{L05} & Order series and class sieve\par \textbf{discrepancy} printed product 1.15706139. \emph{Unrounded at C1=7.8209 gives 1.157006 given unchecked sum 1.0991. At 8 about 1.1606}}
\entry{\textbf{M17}\par estimate\par proved & r$_2$ mean in class 0 mod $\ell$=2\textasciicircum{}m$-$\allowbreak{}1\par\textbf{$\sim$$\ell$/\allowbreak{}($\varphi$($\ell$) log 2)} & Elsholtz \& Schlage-Puchta 2014\par ESP 2014 preprint, Thm 3 proof. Published version Math. Z. 288 (2018) not checked \cite{L05} & PNT in progressions\par ---}
\entry{\textbf{M18}\par lower\par proved & F11 multiplicity peaks\par\textbf{limsup r(n)/\allowbreak{}log log n >0} & Chen \& Ding 2023\par Q. J. Math. 74, application via Xu--Chen after Thm 1.3 \cite{CD23} & Sparse translates\par ---}
\entry{\textbf{N01}\par estimate\par numerical & C45\par\textbf{$\approx$0.434} & F. Romani 1983\par Calcolo 20, 319--336 via \S{}1 (CNR dates it 1984) \cite{L02} & Bombieri heuristic\par ---}
\entry{\textbf{N02}\par estimate\par conditional & Surrogate T\_Q plus powers, moment j\par\textbf{average of Poisson raw moments with means $\gamma$\_Q(m)/\allowbreak{}log 2 over m mod Q} & G. \& I. Del Corso, Dvornicich \& Romani 2020\par Pisa manuscript B1 \cite{N02} & Heuristic distribution assumptions, fixed squarefree Q\par --- \emph{Surrogate, passage to primes conjectural}}
\entry{\textbf{N03}\par estimate\par conditional & Same surrogate density\par\textbf{mean\_m[1$-$\allowbreak{}exp($-$\allowbreak{}$\gamma$\_Q(m)/\allowbreak{}log 2)]} & G. \& I. Del Corso, Dvornicich \& Romani 2020\par B2 \cite{N02} & Zero-count complement\par ---}
\entry{\textbf{N04}\par estimate\par numerical & C45\par\textbf{F$\approx$0.437641, G$_6$$\approx$0.437645} & G. \& I. Del Corso, Dvornicich \& Romani 2020\par \S{}4 \cite{N02} & Fit counts up to 2\textasciicircum{}48\par ---}
\entry{\textbf{N05}\par estimate\par numerical & C45\par\textbf{s=1 [0.437572,0.437714], s=6 [0.437541,0.437752]} & G. \& I. Del Corso, Dvornicich \& Romani 2020\par \S{}4 \cite{N02} & Fitted ranges\par --- \emph{No rigorous error bars}}
\entry{\textbf{N06}\par estimate\par numerical & C45\par\textbf{m$\approx$0.437588, M$\approx$0.437863} & G. \& I. Del Corso, Dvornicich \& Romani 2020\par \S{}4 \cite{N02} & Lower and upper extrapolations\par --- \emph{Not inequalities}}
\entry{\textbf{F01}\par lower\par proved & p+\allowbreak{}F\_k\par\textbf{>0} & K.S.E. Lee 2010\par IJNT via Ballot--Luca \cite{F01} & Fibonacci divisibility and second moment\par Also follows from F02}
\entry{\textbf{F02}\par lower\par proved & p+\allowbreak{}u\_k including Lucas\par\textbf{>0} & Ballot \& Luca 2013\par Acta Arith. Thm 1 \cite{F01} & Nondegenerate integral recurrence, simple nonzero roots, rank one requires root modulus $\ge$2\par ---}
\entry{\textbf{F03}\par lower\par proved & p+\allowbreak{}F\_k\par\textbf{$\ge$0.0254905} & Liu \& Xue 2021\par IJNT 17, 1815--1823 (secondary report) \cite{F03} & Quantitative lower estimate, method unconfirmed\par Xu--Chen cite weaker 0.025}
\entry{\textbf{F04}\par lower\par proved & p+\allowbreak{}F\_k in 1 to 37 ways\par\textbf{$\ge$0.143} & R.J. Wang \& Y.G. Chen 2023\par IJNT 19, 873--889, abstract \cite{F04} & Bounded multiplicity, proof unavailable\par Xu--Chen cite support value \emph{Does not say 0.143 unique}}
\entry{\textbf{F05}\par lower\par proved & p+\allowbreak{}F\_k uniquely\par\textbf{>0} & Y.G. Chen \& R.J. Wang 2024\par Acta Math. Sin. 67, 259--272 \cite{F05} & Uniqueness, attribution follows Xu--Chen\par --- \emph{Gao preprint attributes to reversed author pair}}
\entry{\textbf{F06}\par lower\par proved & Missing p\textasciicircum{}$\alpha$+\allowbreak{}F\_k, $\alpha$$\ge$1\par\textbf{infinite AP, hence >0} & J. \v{S}iurys 2016\par IJNT via Gao \S{}1 \cite{F06} & Simultaneous exclusion\par ---}
\entry{\textbf{F07}\par lower\par proved & Missing p+\allowbreak{}L\_k\par\textbf{>0} & R.J. Wang 2025\par Period. Math. Hung. abstract \cite{F07} & Complement construction\par --- \emph{Gao describes positive side, publisher states complement}}
\entry{\textbf{F08}\par lower\par proved & Missing both p+\allowbreak{}F\_m and q+\allowbreak{}L\_n\par\textbf{infinite AP, hence >0} & R.J. Wang 2026\par Front. Math. abstract \cite{F08} & Covering system\par ---}
\entry{\textbf{F09}\par lower\par proved & p+\allowbreak{}$\Sigma$F\_(k\_i\textasciicircum{}r\_i), integer r\_i$\ge$1, $\Sigma$1/\allowbreak{}r\_i$\ge$1\par\textbf{>0} & Chen \& Xu 2024\par via Xu--Chen \S{}1 \cite{M18} & Sparse index sums\par ---}
\entry{\textbf{F10}\par lower\par proved & Missing p+\allowbreak{}F\_(a$^2$)+\allowbreak{}F\_(b$^2$)\par\textbf{infinite AP, hence >0} & Xu \& Chen 2025\par arXiv Thm 1.1 \cite{M18} & Modular cover\par ---}
\entry{\textbf{F11}\par lower\par proved & p+\allowbreak{}F\_(a$^2$)+\allowbreak{}F\_(b$^2$), 0$\le$a$\le$b, exactly one\par\textbf{>0} & Xu \& Chen 2025\par Thm 1.2 \cite{M18} & Sieve and restricted indices\par ---}
\entry{\textbf{F12}\par lower\par proved & F11 form, at least two\par\textbf{>0} & Xu \& Chen 2025\par Thm 1.3 \cite{M18} & Multiplicity construction\par ---}
\entry{\textbf{F13}\par lower\par claimed (proof omitted) & p+\allowbreak{}F\_k in at least three ways\par\textbf{>0} & Xu \& Chen 2025\par Remark after Thm 1.3 \cite{M18} & Analogy to F12, proof omitted\par ---}
\entry{\textbf{F14}\par estimate\par numerical & p+\allowbreak{}$\Sigma$F\_(k\_i$^2$), k\_i$\ge$0\par\textbf{6 terms cover 2 through 10\textasciicircum{}8, 5 miss 12877723} & Xu \& Chen 2025\par After Problem 1.6 \cite{M18} & Finite computation\par \textbf{confirmed} Five terms miss exactly 12877723, 13445485 and 14542811. Six terms cover every integer in [2,10\textasciicircum{}8].}
\entry{\textbf{F15}\par lower\par proved & p+\allowbreak{}F\_(2\textasciicircum{}k)+\allowbreak{}F\_q, q prime\par\textbf{>0} & Y. Gao 2026\par AIMS Math. abstract \cite{F15} & Second moment\par ---}
\entry{\textbf{F16}\par lower\par proved & Missing F15 form\par\textbf{>1/\allowbreak{}2} & Y. Gao 2026\par AIMS Math. abstract \cite{F15} & Exceptions\par --- \emph{Stronger than AP alone in arXiv v1}}
\entry{\textbf{F17}\par lower\par claimed (proof omitted) & p+\allowbreak{}L\_(2\textasciicircum{}k)+\allowbreak{}L\_q and complement\par\textbf{both >0} & Y. Gao 2026\par arXiv Remark 1 \cite{F06} & Lucas analogue stated without details\par ---}
\entry{\textbf{A01}\par lower\par proved & Odd C45 exceptions\par\textbf{two APs, 992077 and 3292241 mod 11184810} & Y.G. Chen by 2024\par via Chen--Dai--Li \S{}1 \cite{L02} & Disprove one AP plus density-zero remainder\par Included in A02}
\entry{\textbf{A02}\par lower\par proved & Odd C45 exceptions\par\textbf{$\ge$48/\allowbreak{}11184810} & Chen, Dai \& Li 2024\par Thms 1--2 \cite{L02} & 48 disjoint APs, minimal modulus 11184810, exhaustive there\par \textbf{confirmed} 48 distinct APs $\times$ 24 exponents, 0 prime exceptions}
\entry{\textbf{A38}\par structure\par proved & Odd C45 exceptions U\par\textbf{No finite union of APs plus a density-zero set} & Y.G. Chen 2024\par v3 Thm 1.1 \cite{ChenU} & Covering congruences\par --- \emph{Erd\H{o}s \#16}}
\entry{\textbf{A03}\par lower\par proved & Longest gap up to x in p+\allowbreak{}b\textasciicircum{}k, k$\ge$1\par\textbf{$\gg$log log x for fixed b$\ge$2} & A. Radomskii 2026\par arXiv Thm 1.1 and extension \cite{A03} & Truncated divisor products, cover translates\par ---}
\entry{\textbf{A04}\par lower\par proved & Odd integers neither sum nor difference of two prime powers\par\textbf{infinitely many} & Cohen \& Selfridge 1975\par Math. Comp. via Chen \cite{A04} & Covering\par ---}
\entry{\textbf{A05}\par lower\par refuted & Missing $\pm$2\textasciicircum{}a$\pm$p\textasciicircum{}$\alpha$\par\textbf{47867742\allowbreak{}23206688\allowbreak{}00476110\allowbreak{}79 mod 66483034\allowbreak{}02501871\allowbreak{}16398625\allowbreak{}27490} & Z.W. Sun 2000\par PAMS 128 p.998 via Sun--Le \S{}1 \cite{A05} & Covering all sign choices\par \textbf{discrepancy} p+\allowbreak{}32=A+\allowbreak{}33M for prime p. \emph{Sun (2004) gives 66483084\allowbreak{}96158851\allowbreak{}01240106\allowbreak{}91590. Common odd divisor for both signs for every exponent modulo 720. Prime-power equality not checked by this calculation.}}
\entry{\textbf{A06}\par lower\par proved & Odd exceptions to 2\textasciicircum{}a$\pm$p\textasciicircum{}$\alpha$\par\textbf{AP of blocks of 5 consecutive odd numbers} & Y.G. Chen 2005\par Math. Comp. via Chen \cite{A04} & Covering\par Chen--Tang 2008 explicit AP}
\entry{\textbf{A07}\par lower\par proved & Odd exceptions to two prime powers\par\textbf{AP of blocks of 8 consecutive odd numbers} & Y.G. Chen 2009\par Bull. Aust. Math. Soc. \cite{A04} & Force distinct odd prime divisors\par ---}
\entry{\textbf{A08}\par lower\par proved & Odd exceptions to c(2\textasciicircum{}a+\allowbreak{}2\textasciicircum{}b)+\allowbreak{}p\textasciicircum{}$\alpha$\par\textbf{infinitely many, c a Fermat number} & Sun \& Le 2001\par Acta Arith. Thm 2 \cite{A05} & Fermat numbers\par ---}
\entry{\textbf{A09}\par lower\par proved & Odd exceptions N(x) to p+\allowbreak{}2\textasciicircum{}a+\allowbreak{}2\textasciicircum{}b\par\textbf{$\gg$log log x} & R. Crocker 1971\par via Ding--Sun--Zhao \S{}1 \cite{A09} & Refined covering\par ---}
\entry{\textbf{A10}\par lower\par proved & N(x), even allowing prime powers\par\textbf{$\gg$x exp($-$\allowbreak{}C log x $\cdot$\allowbreak{} log$_4$ x/\allowbreak{}log$_3$ x)} & H. Pan 2011\par Acta Arith. Thm 1.1 \cite{A10} & Covering and sieve, iterated logs\par Prime version restated in A11}
\entry{\textbf{A11}\par lower\par proved & N(x), positive exponents\par\textbf{$\gg$\_$\eta$ x exp($-$\allowbreak{}(4+\allowbreak{}$\eta$)log x $\cdot$\allowbreak{} log$_3$ x/\allowbreak{}log$_2$ x), $\eta$>0} & Ding, Sun \& Zhao 2026\par arXiv Thm 1.1 \cite{A09} & Fermat numbers and flexible cover\par --- \emph{Sublinear guarantee}}
\entry{\textbf{A12}\par lower\par proved & p plus k positive powers of two\par\textbf{covered fraction of odds tends to 1 as k$\to$$\infty$} & Gallagher 1975\par via Ding--Sun--Zhao \S{}1 \cite{A09} & Many summands\par --- \emph{No assertion of full coverage for fixed k}}
\entry{\textbf{A13}\par lower\par proved & p+\allowbreak{}2\textasciicircum{}(2\textasciicircum{}k)+\allowbreak{}m!\par\textbf{>0} & Elsholtz, Luca \& Planitzer 2018\par Ramanujan J. Thm 1 \cite{A13} & Sparse second moment\par ---}
\entry{\textbf{A14}\par lower\par proved & Odd exceptions to A13\par\textbf{$\ge$61585082\allowbreak{}96692738\allowbreak{}73/\allowbreak{}24595658\allowbreak{}76494606\allowbreak{}882, all exceptions >3/\allowbreak{}4} & Elsholtz, Luca \& Planitzer 2018\par Thms 3--4 manuscript \cite{A14} & Residue count, separate missing AP\par ---}
\entry{\textbf{A15}\par lower\par proved & p+\allowbreak{}2\textasciicircum{}(2\textasciicircum{}k)+\allowbreak{}2\textasciicircum{}q, q prime\par\textbf{>0} & Elsholtz, Luca \& Planitzer 2018\par Thm 2 \cite{A13} & Sparse second moment\par ---}
\entry{\textbf{A16}\par lower\par proved & Odd exceptions to A15, k$\ge$1\par\textbf{$\ge$1/\allowbreak{}6} & Elsholtz, Luca \& Planitzer 2018\par Thm 5 manuscript \cite{A14} & Congruence obstruction plus AP\par ---}
\entry{\textbf{A17}\par lower\par proved & p+\allowbreak{}2\textasciicircum{}(a$^2$)+\allowbreak{}2\textasciicircum{}(b$^2$)\par\textbf{>0} & Y. Ding 2022\par Acta Arith. \cite{A17} & Pair sieve\par ---}
\entry{\textbf{A18}\par lower\par proved & A17 unique representation\par\textbf{>0} & Xu \& Chen 2025\par IJNT 21, 153--175 \cite{A18} & Multiplicity restriction\par ---}
\entry{\textbf{A18a}\par ---\par --- & Exceptions to p+\allowbreak{}2\textasciicircum{}(a$^2$)+\allowbreak{}2\textasciicircum{}(b$^2$)\par\textbf{---} & Xu \& Chen 2026\par Period. Math. Hungar. 93, 127--130 \cite{A18a} & ---\par --- \emph{Bibliographic reference only}}
\entry{\textbf{A19}\par lower\par proved & p+\allowbreak{}$\Sigma$2\textasciicircum{}floor(k\_i\textasciicircum{}r\_i), r\_i>0, at least one integer\par\textbf{>0 if $\Sigma$1/\allowbreak{}r\_i$\ge$1} & Chen \& Xu 2024\par JNT 258, 66--93 \cite{CX24} & Mixed powers\par ---}
\entry{\textbf{A20}\par lower\par proved & p+\allowbreak{}$\Sigma$2\textasciicircum{}floor(k\_i\textasciicircum{}r\_i), arbitrary positive real r\_i\par\textbf{>0 iff $\Sigma$1/\allowbreak{}r\_i$\ge$1, otherwise density 0} & Ding \& Zhai 2024/\allowbreak{}25\par arXiv Thm 1 \cite{A19} & Remove integer hypothesis\par ---}
\entry{\textbf{A21}\par lower\par proved & A19 integer r\_i, $\Sigma$1/\allowbreak{}r\_i<1\par\textbf{relative uniqueness tends to 1 among represented odds} & Y.G. Chen 2026\par Front. Math. II abstract \cite{A21} & Count distinct p+\allowbreak{}shift decompositions\par ---}
\entry{\textbf{A39}\par lower\par proved & A19 positive integer r\_i, $\Sigma$1/\allowbreak{}r\_i=1\par\textbf{>0 with $\ge$m distinct decompositions, each fixed m} & X.H. Yan 2026\par Cor. 1.2 \cite{Yan} & Count distinct p+\allowbreak{}shift decompositions\par --- \emph{Permutations alone do not count}}
\entry{\textbf{A22}\par lower\par proved & A19 integer r\_i, $\Sigma$1/\allowbreak{}r\_i>1\par\textbf{>0 with $\ge$m distinct decompositions, each fixed m} & Y.G. Chen 2026\par Front. Math. II abstract \cite{A21} & Includes p+\allowbreak{}2\textasciicircum{}a+\allowbreak{}2\textasciicircum{}b\par ---}
\entry{\textbf{A23}\par lower\par proved & P$_2$+\allowbreak{}2\textasciicircum{}q, q prime\par\textbf{>0} & Li \& Pan 2008\par Acta Arith. Thm 1 \cite{A23} & Almost primes and sieve\par ---}
\entry{\textbf{A24}\par lower\par proved & P$_2$+\allowbreak{}a\textasciicircum{}a\par\textbf{>0} & Ding, Li \& Li 2026\par arXiv abstract \cite{A24} & Almost-prime second moment\par ---}
\entry{\textbf{A25}\par lower\par proved & 2\textasciicircum{}(2\textasciicircum{}n)$-$\allowbreak{}5, n$\ge$4\par\textbf{no sum of two prime powers} & Sun \& Le 2001\par Acta Arith. Cor 1 \cite{A05} & Diophantine exclusion, n=3 exceptional\par ---}
\entry{\textbf{A26}\par lower\par proved & Missing p+\allowbreak{}2\textasciicircum{}a+\allowbreak{}2\textasciicircum{}b, a,b distinct positive\par\textbf{includes 2\textasciicircum{}(2\textasciicircum{}n)$-$\allowbreak{}1 for n$\ge$3} & Schinzel and Crocker by 1971\par via Sun--Le \S{}1 \cite{A05} & Fermat divisibility\par ---}
\entry{\textbf{A27}\par estimate\par proved & Odd exceptions to two prime powers\par\textbf{same densities as odd exceptions to p+\allowbreak{}2\textasciicircum{}k} & Elementary corollary ---\par Definition in Chen \cite{A04} & Extra odd p\textasciicircum{}$\alpha$, $\alpha$$\ge$2, yield O($\surd$x log$^2$x) integers\par Counting argument in inventory}
\entry{\textbf{A28}\par lower\par conditional & N(x) under bounded gaps between composite Fermat indices\par\textbf{$\gg$x\textasciicircum{}$\varepsilon$ for some $\varepsilon$>0} & Granville \& Soundararajan 1998\par via Pan \S{}1 \cite{A10} & Fermat covering\par Superseded by A10}
\entry{\textbf{A29}\par lower\par proved & Odd exceptions to p\textasciicircum{}$\alpha$+\allowbreak{}2\textasciicircum{}a+\allowbreak{}2\textasciicircum{}b with a,b>0\par\textbf{infinitely many} & P.Z. Yuan 2004\par via CFT \S{}1 \cite{A29} & Fermat numbers\par ---}
\entry{\textbf{A30}\par lower\par proved & E\_b(x), odd b not 2\textasciicircum{}j$-$\allowbreak{}1\par\textbf{$\gg$\_b log x, AP length $\gg$\_b log x/\allowbreak{}(log log x)\textasciicircum{}3} & Chen, Feng \& Templier 2008\par Acta Arith. Thm 1 \cite{A29} & Congruence construction\par ---}
\entry{\textbf{A31}\par lower\par conditional & E\_b(x), even b, some composite b\textasciicircum{}(2\textasciicircum{}m)+\allowbreak{}1 for m$\ge$10\par\textbf{$\gg$ log log x} & Chen, Feng \& Templier 2008\par Thm 2 \cite{A29} & Fermat factors\par ---}
\entry{\textbf{A32}\par lower\par conditional & E\_b(x), even b, infinitely many composite b\textasciicircum{}(2\textasciicircum{}m)+\allowbreak{}1\par\textbf{limsup E\_b(x)/\allowbreak{}x\textasciicircum{}(1/\allowbreak{}4)=$\infty$} & Chen, Feng \& Templier 2008\par Thm 3 \cite{A29} & Contrapositive\par ---}
\entry{\textbf{A33}\par lower\par conditional & E\_b(x), even b, finitely many prime b\textasciicircum{}(2\textasciicircum{}m)+\allowbreak{}1\par\textbf{limsup E\_b(x)/\allowbreak{}$\surd$x>0} & Chen, Feng \& Templier 2008\par Thm 3$'$ \cite{A29} & Contrapositive\par ---}
\entry{\textbf{A34}\par lower\par conditional & E\_b(x), b as A30, infinitely many composite (b\textasciicircum{}(2\textasciicircum{}m)+\allowbreak{}1)/\allowbreak{}2\par\textbf{limsup E\_b(x)/\allowbreak{}(x\textasciicircum{}(1/\allowbreak{}4) log x)=$\infty$} & Chen, Feng \& Templier 2008\par Thm 4 \cite{A29} & Contrapositive\par ---}
\entry{\textbf{A35}\par lower\par conditional & E\_b(x), b as A30, finitely many prime (b\textasciicircum{}(2\textasciicircum{}m)+\allowbreak{}1)/\allowbreak{}2\par\textbf{limsup E\_b(x)/\allowbreak{}($\surd$x log x)>0} & Chen, Feng \& Templier 2008\par Thm 4$'$ \cite{A29} & Contrapositive\par ---}
\entry{\textbf{A36}\par estimate\par conditional & Odd exceptions to p+\allowbreak{}2\textasciicircum{}a+\allowbreak{}k$\cdot$\allowbreak{}2\textasciicircum{}b, fixed positive odd k\par\textbf{predicted $\gg$\_\{k,$\varepsilon$\} x\textasciicircum{}(1$-$\allowbreak{}$\varepsilon$) for all $\varepsilon$>0} & B. Poonen 2009\par via Pan \S{}1 \cite{A10} & Heuristic only\par --- \emph{No proof claimed}}
\entry{\textbf{A37}\par lower\par proved & Longest binary gap up to x\par\textbf{$\gg$log log x/\allowbreak{}log log log x} & Kalmynin \& Konyagin 2026\par Chebyshevskii Sb. Thm 1 via Radomskii \cite{A03} & Primitive divisors, alternative ERH proof\par --- \emph{Superseded by A03}}
\entry{\textbf{T01}\par lower\par compromised & C45\par\textbf{$\ge$0.109406} & T.S. Tomar 2026\par GitHub v2 \cite{T01} & $\ell$$_0$, class sieve 8\par Author proofs \emph{R01}}
\entry{\textbf{T02}\par lower\par compromised & C45\par\textbf{$\ge$0.117953} & T.S. Tomar 2026\par GitHub v2 \cite{T01} & $\ell$$_0$, also assumes 6.7814\par Author proofs \emph{R01}}
\entry{\textbf{T03}\par lower\par compromised & C45\par\textbf{$\ge$0.110118} & T.S. Tomar 2026\par GitHub v3 \cite{T03} & Revised checker\par Author checker \emph{R01}}
\entry{\textbf{T04}\par lower\par compromised & C45\par\textbf{$\ge$0.118601} & T.S. Tomar 2026\par GitHub v3 \cite{T03} & Also assumes 6.7814\par Author checker \emph{R01}}
\entry{\textbf{T05}\par lower\par compromised & C45\par\textbf{$\ge$0.110449} & T.S. Tomar 2026\par GitHub v4 \cite{T05} & Divisor grouping\par Author checker \emph{R01}}
\entry{\textbf{T06}\par lower\par compromised & C45\par\textbf{$\ge$0.118747} & T.S. Tomar 2026\par GitHub v4 \cite{T05} & Also assumes 6.7814\par Author checker \emph{R01}}
\entry{\textbf{T07}\par lower\par compromised & C45\par\textbf{$\ge$0.118859} & T.S. Tomar 2026\par GitHub v5 \cite{T07} & $\ell$$_1$, also assumes 6.7814\par Author checker \emph{R01}}
\entry{\textbf{T08}\par estimate\par numerical & C45\par\textbf{$\approx$0.121009} & T.S. Tomar 2026\par Hexagon \S{}5 \cite{L14} & Hypothetical 8/\allowbreak{}6.5 on $\ell$$_0$\par --- \emph{Floating, R01}}
\entry{\textbf{T09}\par estimate\par numerical & C45\par\textbf{$\approx$0.127623} & T.S. Tomar 2026\par Hexagon \S{}5 \cite{L14} & Hypothetical 8/\allowbreak{}6 on $\ell$$_0$\par --- \emph{Floating, R01}}
\entry{\textbf{T10}\par estimate\par numerical & C45\par\textbf{$\approx$0.174945} & T.S. Tomar 2026\par Hexagon \S{}5 \cite{L14} & Hypothetical 8/\allowbreak{}4 on $\ell$$_0$\par --- \emph{Floating, R01}}
\entry{\textbf{T11}\par estimate\par numerical & C45\par\textbf{$\approx$0.118891} & T.S. Tomar 2026\par Hexagon \S{}5 \cite{L14} & Hypothetical 7.8209/\allowbreak{}6.7814 on $\ell$$_0$\par --- \emph{Floating, R01}}
\entry{\textbf{T12}\par estimate\par numerical & C45\par\textbf{$\approx$0.110119} & T.S. Tomar 2026\par Hexagon \S{}5 \cite{L14} & Hypothetical 8/\allowbreak{}7.8209 on $\ell$$_0$\par --- \emph{Floating, R01. Not certified despite later table}}
\entry{\textbf{T13}\par estimate\par numerical & C45 LP on $\ell$$_3$\par\textbf{0.11082762\allowbreak{}92\ldots{} and 0.11918092\allowbreak{}94\ldots{}} & T.S. Tomar 2026\par Hexagon formal verification \cite{L14} & Lean computation with different stopped branches\par Author Lean with hypotheses \emph{R01, second assumes 6.7814}}
\entry{\textbf{T14}\par estimate\par numerical & Period 24 comparison LP\par\textbf{0.107896} & T.S. Tomar 2026\par Hexagon JT comparison \cite{L14} & Class/\allowbreak{}total 8/\allowbreak{}8, radical modulus\par Compare L09 \emph{LP output only}}
\entry{\textbf{T15}\par estimate\par numerical & Period 24 comparison LP\par\textbf{0.125340} & T.S. Tomar 2026\par Hexagon JT comparison \cite{L14} & 6.7814/\allowbreak{}6.7814\par Compare L13 \emph{LP output only}}
\entry{\textbf{T16}\par estimate\par numerical & Period 24 comparison LP\par\textbf{0.110125} & T.S. Tomar 2026\par Hexagon JT comparison \cite{L14} & 7.8209/\allowbreak{}7.8209\par Compare L12 \emph{LP output only}}
\entry{\textbf{T17}\par estimate\par numerical & Giraudin $\ell$E evaluation\par\textbf{$\approx$0.1108391 or 0.1108642} & R. Salavatov 2026 \textbf{(ours)}\par Hexagon earlier certificates \cite{L21} & Insert R02 or R03 upper respectively\par Giraudin partial sums, independent evaluator \emph{Diagnostic, not L16}}

\endgroup
\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}